\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr,float}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\dist}{\operatorname{dist}}\newcommand{\TV}{\operatorname{TV}}\newcommand{\diag}{\operatorname{diag}}\newcommand{\norm}[1]{\lVert #1\rVert}
\allowdisplaybreaks[2]
\title{A certified six-point least favorable prior\ for an anisotropic Gaussian linear functional}
\author{Atsuo Sadahiro\\ \small ORCID: 0009-0007-0245-0426}
\date{15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider squared-error estimation of a scalar linear functional on the Euclidean unit disk from a two-dimensional anisotropic Gaussian observation. For information matrix $\diag(1,20)$ and target direction $(1,1)/\sqrt2$, a computer-assisted proof certifies a unique least favorable prior consisting of six distinct boundary points in three antipodal pairs. The posterior risk has exactly these six maximizers and a quantitative quadratic separation from them. A Gaussian Gram estimate yields explicit lower bounds on the Bayes-risk deficit in terms of Wasserstein distance and projected mass differences, including a uniform positive deficit for priors supported on at most five points. We further obtain a uniform deficit for priors carried by any affine line, even with infinite support, and a positive uniform loss when the observation is restricted to one linear scalar statistic. Two numerical implementations verify the requisite enclosures, using common analytic error estimates. The proof is computational, not formally machine-checked; the verification archive is retained separately from the TeX source.
\end{abstract}

\section{Setting and scope}
Let $K=\{x\in\R^2:\norm{x}\leq1\}$, $P=\diag(1,20)$ and $b=(1,1)^\top/\sqrt2$. Observe $Y=P^{1/2}x+Z$ with $Z\sim N(0,I_2)$ and estimate $c(x)=b^\top x$. Equivalently the score $z=P^{1/2}Y$ has law $N(Px,P)$. For measurable estimators $g$ and Borel probabilities $\nu$ on $K$, write
\begin{align*}
R(g,x)&=\E_x[(g(z)-c(x))^2],& B(\nu)&=\inf_g\int_K R(g,x)\,d\nu(x),\\
R_*&=\inf_g\sup_{x\in K}R(g,x).
\end{align*}
Clipping to $[-1,1]$ cannot increase squared loss, so bounded estimators suffice. A least favorable prior maximizes $B$ over all such probabilities. We denote its posterior mean by $g_\nu$.

There is substantial prior work on bounded Gaussian estimation, both for scalar means \cite{casella} and for vector targets \cite{berry,marchand}. The general Gaussian linear-functional setting of \cite{donoho} gives affine minimax formulas and comparison with unrestricted estimation. Algorithms for discrete least favorable priors were developed in \cite{kempthorne}; global optimization methods using bounded-parameter minimax risk and partial concavity were studied in \cite{gourdin}. The variational characterization of worst Bayes risk and support restrictions in \cite{dytso18} are particularly relevant: their multivariate isotropic vector-target result can have whole spheres as support. The cardinality bounds in \cite{dytso22} concern a finite output alphabet, including quantized Gaussian examples. They do not directly give a cardinality bound for the unquantized observation considered here. We do not claim that finite support, a saddle criterion, nonlinear improvement over affine rules, or a general method of computing discrete priors is new. The contribution addressed here is a certified exact cardinality and uniqueness for one anisotropic scalar-target experiment, with quantitative consequences. A comprehensive priority review remains open.

\section{Main results}
\begin{theorem}[Certified six-point saddle]\label{thm:saddle}
For the experiment above, the numerical enclosures specified in Sections~\ref{sec:root}--\ref{sec:cover} and Appendix~\ref{app:certificate} certify the following conclusions. There is a unique least favorable prior $\pi_*$ on $K$. Its six support points $S=\operatorname{supp}(\pi_*)$ lie on the unit circle and are three antipodal pairs with positive masses. Its posterior mean $g_*$ is minimax, and
\begin{equation}\label{eq:stategap}
 R_*-R(g_*,x)\geq c_0\dist(x,S)^2,\qquad c_0=3/100000,\quad x\in K.
\end{equation}
Equality $R(g_*,x)=R_*$ occurs precisely on $S$. Every minimax estimator agrees with $g_*$ up to Lebesgue null sets. The risk satisfies
\begin{equation}\label{eq:value}
 0.2412382209026<R_*<0.2412382261788.
\end{equation}
\end{theorem}
The rational center of the root defining $\pi_*$ is given below; the displayed interval in \eqref{eq:value} holds in both numerical routes. The original integer route gives the slightly narrower interval $(0.2412382209217,0.2412382261598)$.
\begin{theorem}[Quantitative stability]\label{thm:stable}
Under the enclosures of Theorem~\ref{thm:saddle} and the Gram certificate in Section~\ref{sec:gram}, for every Borel prior $\nu$ on $K$, with $Q_S$ any fixed-index measurable nearest-point projection onto $S$,
\begin{align}
R_*-B(\nu)&\geq C_W W_1(\nu,\pi_*)^2,\label{eq:w1}\\
R_*-B(\nu)&\geq C_T \TV((Q_S)_\#\nu,\pi_*)^2,\label{eq:tv}\\
 C_W&=\frac{3306919203}{410133083030640100000},\qquad
 C_T=\frac{1323}{40970800000000}.\nonumber
\end{align}
Here $W_p$ uses the Euclidean transportation cost and $\TV$ is half the $\ell^1$ mass difference for probabilities on $S$. For each finite $p\geq1$,
\begin{equation}\label{eq:wp}
R_*-B(\nu)\geq C_W 2^{-2(p-1)}W_p(\nu,\pi_*)^{2p}.
\end{equation}
The exponent $2p$ cannot be decreased in a uniform positive local lower bound at $\pi_*$. These coefficients are certified lower bounds, not optimal constants.
\end{theorem}
\begin{corollary}[Support size and dimension]\label{cor:dimension}
Under the same enclosures, the deficit for a prior supported on at most $m$ points strictly exceeds the bound in Table~\ref{tab:cardinality}. Moreover, for any affine line $\ell$ with $K\cap\ell\ne\varnothing$, even priors with continuous support on $K\cap\ell$ satisfy
\begin{equation}\label{eq:line}
 R_*-B(\nu)>1.346\times10^{-13},\qquad \nu(K\cap\ell)=1.
\end{equation}
In particular the supremum of the unrestricted minimax risks of all line-segment subexperiments is strictly less than $R_*$, with the same uniform lower bound on their deficits. This line-subexperiment conclusion is distinct from a restriction on the observation statistic or decision rule.
\end{corollary}
\begin{table}[H]\centering
\caption{Conservative uniform deficits for arbitrary finite-support priors. The values are rounded down; support cardinality is an upper bound.}\label{tab:cardinality}
\begin{tabular}{cc}\toprule
Maximum cardinality $m$ & Lower bound for $R_*-B(\nu)$\\\midrule
1 & $2.148\times10^{-11}$\\
2 & $1.286\times10^{-11}$\\
3 & $6.472\times10^{-12}$\\
4 & $2.253\times10^{-12}$\\
5 & $5.633\times10^{-13}$\\\bottomrule
\end{tabular}
\end{table}

\section{Stationary six-point candidate}\label{sec:root}
Parameterize the circle by $v(t)=((1-t^2)/(1+t^2),2t/(1+t^2))^\top$. The candidate $\pi_p$ assigns mass $q_j/2$ to each of $\pm v(t_j)$, with $q_3=1-q_1-q_2$. The five-vector $p=(t_1,t_2,t_3,q_1,q_2)$ has exact rational center
\begin{equation}\label{eq:center}
p_0=\left(\begin{array}{r}
0.128166498462298\\0.0176641418159563\\-0.0755708916791969\\0.3687503151478339\\0.3670890096445175
\end{array}\right).
\end{equation}
All coordinates in this display are exact terminating decimals defining the center, not the root. The stationary point lies within $r_b=4\times10^{-11}$ in infinity norm. The masses in the entire box are positive, and the targets at its six locations are pairwise distinct: the smallest separation for the scaled targets $\sqrt2 c(x_i)$ exceeds $0.18517$.

Let $x_i,w_i$ denote the six locations and masses, $a_i=\sqrt2 c(x_i)$, and set
\[
f_i=w_i e^{x_i^\top z-x_i^\top P x_i/2},\qquad
D=\sum_i f_i,\quad N=\sum_i a_i f_i,\quad L=\sum_i a_i^2 f_i,\quad G=N/D.
\]
The posterior is $G/\sqrt2$ and $B(\pi_p)=\frac12\int(L-N^2/D)\,d\Phi_P$, where $\Phi_P=N(0,P)$. Write subscripts for parameter derivatives and let $T_j=N_j-GD_j$. The gradient and Hessian integrands are
\begin{align}
B_j:&\quad \tfrac12(L_j-2GN_j+G^2D_j),\label{eq:grad}\\
B_{jk}:&\quad \tfrac12(L_{jk}-2GN_{jk}+G^2D_{jk})-T_jT_k/D.\label{eq:hess}
\end{align}
Differentiation is justified by the Gaussian exponential-polynomial envelope on the positive-mass compact parameter box. For a location variable, $f'=f e_1$, $f''=f(e_1^2+e_2)$ with $e_1=(z-Px)^\top x'$ and $e_2=(z-Px)^\top x''-(x')^\top P x'$. For a mass variable the likelihood factor is linear, with derivative $(\mathbf1_{j=k}-\mathbf1_{j=3})e^{x^\top z-x^\top Px/2}/2$. These formulas determine every entry, including mixed derivatives.

The integration grid for \eqref{eq:grad}--\eqref{eq:hess} is $[-14,14]\times[-64,64]$, steps $1/8,1/4$. Uniform analytic allowances of $10^{-14}$ and $10^{-11}$ per gradient and Hessian entry, respectively, are added to the directed finite arithmetic (Appendix~\ref{app:certificate}). On the closed infinity-norm box of radius $10^{-9}$ around $p_0$, the fixed rational matrix
\[
A=\frac{1}{1000}\begin{pmatrix}
-28379&-50748&474&203784&-135031\\
-50748&-165382&-55938&442341&41985\\
474&-55938&-46508&48422&242234\\
203784&442341&48422&-1597463&804471\\
-135031&41985&242234&804471&-2064356
\end{pmatrix}
\]
is a negative definite preconditioner. Rational Schur pivots verify invertibility. Directed gradient and Hessian intervals yield the following certified bounds:
\begin{center}\small
\begin{tabular}{lcc}\toprule
 & Original integer route & Binary interval route\\\midrule
$\sup\norm{I-AB''}_\infty$ & $<0.009784$ & $<0.016205$\\
$\norm{A B'(p_0)}_\infty$ & $<3.293\times10^{-11}$ & $<3.745\times10^{-11}$\\
$\norm{p_*-p_0}_\infty$ & $<3.325\times10^{-11}$ & $<3.807\times10^{-11}$\\\bottomrule
\end{tabular}
\end{center}
Both certify that $p\mapsto p-AB'(p)$ is a contraction mapping the larger closed box into itself, and bound its fixed point by center displacement divided by one minus the contraction constant (using the exact bounds rather than the rounded entries). Banach's theorem provides a unique stationary root there. Since $A$ is negative definite, $AB''$ is similar to the symmetric matrix $(-A)^{1/2}(-B'')(-A)^{1/2}$; its eigenvalues lie within distance less than one of $1$. Thus $B''$ is negative definite. Local prior-parameter concavity alone would not imply global minimaxity.

At the root, the envelope identities for variations of masses and locations give
\begin{align*}
\partial_{q_k} B&=R(g,v(t_k))-R(g,v(t_3)),\quad k=1,2,\\
\partial_{t_j} B&=q_j\partial_t R(g,v(t))|_{t=t_j},\quad j=1,2,3,
\end{align*}
where $g$ is held fixed on the right. The posterior of an antipodal prior is odd, hence its risk is even. All six support risks therefore equal $B(\pi_*)$, and their angular derivatives vanish exactly. This equality is not inferred from approximate stationarity.

\section{Continuous risk certificate}\label{sec:cover}
For fixed receiver $g=g_*$ the following estimates concern all states, not just a sample. The arithmetic certificates apply uniformly to the smaller root box. The score grid is $151\times289$ on $[-15,15]\times[-72,72]$ with steps $1/5,1/2$. The continuous-to-finite allowance for the risk, radial derivative and local Taylor coefficients is $2\times10^{-9}$ per scalar entry. The detailed analytic and arithmetic construction is specified in Appendix~\ref{app:certificate} and the separately retained proof supplement.

\subsection{Local arcs and the boundary band}
With $x=r(\cos\theta,\sin\theta)$, write $r=1$ at each support and let $\delta$ be angular deviation from a support angle. For the three positive representatives the certified angular radii are $d_j=(7/200,7/200,3/100)$. The fixed-receiver risk has the following local gap:
\[
B(\pi_*)-R(g,x)\geq \frac{1-r}{40}+\frac{3}{100000}\delta^2,
\quad 0\leq1-r\leq1/5000,\quad |\delta|\leq d_j.
\]
The angular part uses exact stationarity, the risk Taylor jet through degree eight, the radial derivative jet through degree four, and Cauchy bounds on the tail in the variable $u=4\delta$; the radial part follows from derivative bounds. For the larger annular band $499/500<r\leq1$, $-1/10\leq t\leq3/20$, the radial derivative is positive uniformly. Its verification uses $151$ rational nodes $t_i=-1/10+i/600$. At each node one encloses $R(g,v(t_i))$ and $\partial_r R(g,rv(t_i))|_{r=1}$. Degree-six interpolation over $25$ blocks, each subdivided into $24$ intervals, gives a continuous comparison. The error is bounded by Cauchy's seventh-derivative estimate and the product of distances to the seven interpolation nodes. Bernstein coefficients on each subinterval bound the interpolating polynomial over the whole interval.

Of the $600$ subintervals, $237$ are contained in certified local arcs and $363$ have a risk upper bound strictly below the common risk lower bound. The independently generated bounds give a strict gap exceeding $2.5839\times10^{-7}$ on the latter intervals. The radial derivative bound after inward extension is greater than $0.01108022$. On the strict intervals the boundary gap divided by an upper bound on squared distance to the support exceeds $0.00012557$. In the local intervals the angular coefficient is greater than $3.0706\times10^{-5}$. The identity
\[
\norm{r v(t)-v(t_j)}^2=(1-r)^2+2r(1-\cos\delta)\leq(1-r)^2+\delta^2
\]
then gives \eqref{eq:stategap} on the band, including all inward radii. Central reflection covers the opposite band.

\subsection{The remaining disk}
A square grid with mesh $1/H$, $H=800$, gives $2,563,201$ state nodes on $[-1,1]^2$ and $2,013,768$ closed cells meeting $K$. The band test covers $1,232$ of the meeting cells. For all other $2,012,536$ cells, interval posterior evaluation, integer moment products and derivative-based interpolation give a certified cell risk upper bound. Boundary cells use a disk-aware affine interpolation bound instead of maximizing over an entire square. In the certificate units $V_Q=2\times10^8$, the exact comparison is
\begin{equation}\label{eq:grid}
\left\lfloor (L_B-e_{\mathrm{node}})\,2V_QH^2\right\rfloor-U_C\ \geq\ 12000 D_C .
\end{equation}
Here $L_B$ is a lower bound on the common support risk, $e_{\mathrm{node}}=1039/5000000000$, $U_C$ is the cell upper numerator before that node-error allowance, and $D_C$ is an upper bound for squared distance to $S$ in units of $H^{-2}$. The original and second numerical routes both satisfy this comparison over all nonband cells. Since $12000/(2V_Q)=c_0$, it proves the asserted state gap throughout the remaining disk. The lower bound on the unnormalized positive gap numerator in the second route is $172642352$. No unresolved cells remain. The grid and the band proofs use shared analytic bounds; in particular, a second computation is not a second derivation of those bounds.

\section{Saddle and uniqueness}
For any estimator $h$, $B(\pi_*)\leq\int R(h,x)d\pi_*\leq\sup_K R(h,x)$. The global certificate gives $\sup_K R(g_*,x)=B(\pi_*)$. Hence $R_*=B(\pi_*)$ and $g_*$ is minimax. Any prior has $B(\nu)\leq R_*$. The posterior squared-loss orthogonality identity gives
\[
\int (h-g_*)^2\,dP^{\mathrm{obs}}_{\pi_*}\leq\sup_K R(h,x)-R_* ,
\]
where $P^{\mathrm{obs}}_{\pi_*}$ is the score marginal. Since it has everywhere-positive density, any minimax estimator agrees with $g_*$ almost everywhere with respect to Lebesgue measure.

To prove uniqueness of the prior, suppose $B(\nu)=R_*$. Both inequalities in $B(\nu)\leq\int R(g_*,x)d\nu\leq R_*$ must be equalities. The state gap implies $\nu(S)=1$, and posterior orthogonality implies $g_\nu=g_*$ almost everywhere and then everywhere by continuity. Write $u_i\geq0$ for its six masses, $\alpha_i=w_i e^{-x_i^\top Px_i/2}$ and $\beta_i=u_i e^{-x_i^\top Px_i/2}$. Multiplying the two posterior denominators yields
\[
\sum_{i<j}(c(x_i)-c(x_j))(\alpha_i\beta_j-\alpha_j\beta_i)
 e^{(x_i+x_j)^\top z}=0.
\]
Distinct exponent vectors give linearly independent functions, by restricting to a line avoiding finitely many coincidences. On the planar unit circle, a nonzero chord sum uniquely specifies its unordered endpoints: the midpoint $m$ determines the displacement up to sign, perpendicular to $m$ with length $\sqrt{1-\norm m^2}$. Consequently each nonantipodal pair has its own exponent vector. Targets are distinct; hence $\alpha_i\beta_j=\alpha_j\beta_i$ for every nonantipodal pair. This graph is the complete graph on six vertices minus three antipodal edges and is connected. All $u_i/w_i$ are equal, even when zero masses are initially allowed. Normalization gives $\nu=\pi_*$. This proves Theorem~\ref{thm:saddle} over arbitrary Borel priors, not merely the symmetric family.

\section{A Gaussian Gram estimate and stability}\label{sec:gram}
For a prior $\eta$, define $F_\eta=\int e^{x^\top z-x^\top Px/2}d\eta(x)$ and $N_\eta=\int c(x)e^{x^\top z-x^\top Px/2}d\eta(x)$, and let $H_\eta=F_{\pi_*}N_\eta-N_{\pi_*}F_\eta$. For signed measures the same definitions are linear. With $\gamma=N(0,I_2/2)$, put $d=\int\dist(x,S)d\nu$, $n=\norm{H_\nu}_{L^2(\gamma)}$, and $E=R_*-B(\nu)$. Orthogonality gives the exact decomposition
\begin{equation}\label{eq:orthog}
E=\int[R_*-R(g_*,x)]d\nu(x)+\int\frac{\phi_P H_\nu^2}{F_{\pi_*}^2 F_\nu}\,dz.
\end{equation}
All denominators are positive. As $F_\eta(z)\leq e^{\norm z}$ for probabilities, the density ratio to $\gamma$ in the second term is bounded below by
\[
\frac{1}{2\sqrt{20}}e^{\norm z^2/2-3\norm z}\geq\frac{e^{-9/2}}{2\sqrt{20}}>\frac1{1000}=:k.
\]
Jensen and \eqref{eq:stategap} yield $E\geq c_0 d^2+k n^2$.

Let $q=(Q_S)_\#\nu$, $T=\TV(q,\pi_*)$. We next establish $\norm{H_q-H_\nu}_{L^2(\gamma)}\leq L_0 d$ with $L_0=32/3$. For a support point $v$ set
\[
h_v(x,z)=(c(x)-c(v))e^{-(v^\top Pv+x^\top Px)/2+(v+x)^\top z}.
\]
For a unit direction $e$, differentiate in $x$. The exponential factor has norm $\exp(v^\top x-(19/2)(v_2^2+x_2^2))$ in $L^2(\gamma)$. Under the corresponding tilted Gaussian, the score has mean $v+x$ and covariance $I_2/2$. Minkowski gives the upper bound for the directional derivative
\[
e^{v^\top x-(19/2)(v_2^2+x_2^2)}
\left[1+|c(x)-c(v)|(1/\sqrt2+1+19|x_2|)\right].
\]
Use $v^\top x\leq1-\norm{x-v}^2/2$, $|c(x)-c(v)|\leq\norm{x-v}$ and $\sup_s19|s|e^{-19s^2/2}=\sqrt{19/\mathrm e}$. The result is bounded by $\mathrm e+\sqrt{\mathrm e}(1/\sqrt2+1+\sqrt{19/\mathrm e})<32/3$. Integrate along the segment from $x$ to $Q_S(x)$ in the convex disk and average over $\nu$ and $\pi_*$. The claimed Lipschitz bound follows; Gaussian domination justifies the interchanges.

\subsection{Mass coercivity}
Let $u\in\R^5$ be the first five entries of the six mass differences $q-\pi_*$, so the last is $-\sum_i u_i$. Then $\norm{H_q}^2=u^\top M_*u$, where $M_*$ is the $5\times5$ Gram matrix of the columns associated with differences $\delta_{x_j}-\delta_{x_6}$. To compute it, expand each column as a finite sum over ordered pairs of the six support points. All scalar integrals use $\int e^{a^\top z}d\gamma=e^{\norm a^2/4}$. Directed rational intervals, or the second directed binary evaluation, enclose each entry uniformly in the root box. For a symmetric interval matrix of midpoint $M$ and radius matrix $E_M$, set $L=M-\diag(E_M\mathbf1)$. The inequality $2|u_i u_j|\leq u_i^2+u_j^2$ proves $M_*\succeq L$. Exact rational Schur complements certify positive definiteness of $L$.

Since the mass differences sum to zero, $T=\max_{\lambda\in\{0,1\}^5\setminus\{0\}}|\lambda^\top u|$. A subset containing the sixth point may be replaced by its complement. By Cauchy--Schwarz in the $L$-inner product, $|\lambda^\top u|^2\leq(\lambda^\top L^{-1}\lambda)u^\top L u$. All $31$ exact dual solves verify
\[
\frac{49}{400000}\max_\lambda\lambda^\top L^{-1}\lambda<1.
\]
In the second route the maximum is less than $8162.644$. Thus $\norm{H_q}^2\geq c_g T^2$, where $c_g=49/400000$. Combining with the Lipschitz bound gives $\sqrt{c_g}T\leq n+L_0d$. Weighted Cauchy--Schwarz and \eqref{eq:orthog} prove \eqref{eq:tv}, with $C_T=c_g/(L_0^2/c_0+1/k)$.

The coupling $x\mapsto Q_S(x)$ and the diameter-two bound give $W_1(\nu,\pi_*)\leq d+2T$. With $a_0=11067/1000000$ satisfying $a_0^2<c_g$, one obtains
\[
W_1(\nu,\pi_*)\leq(1+2L_0/a_0)d+(2/a_0)n .
\]
A second weighted Cauchy--Schwarz inequality proves \eqref{eq:w1}, with $C_W=[(1+2L_0/a_0)^2/c_0+(2/a_0)^2/k]^{-1}$. All constants are exactly rational and are checked in the separately retained code.

For finite $p\geq1$, $W_p^p\leq2^{p-1}W_1$ by the diameter of $K$, proving \eqref{eq:wp}. To check sharpness of the exponent, transfer mass $\epsilon$ between two fixed support states. For sufficiently small positive $\epsilon$ all masses stay positive and $F_\nu\geq F_{\pi_*}/2$. The cross-numerator is linear in $\epsilon$; pointwise $|H_\nu|\leq C\epsilon F_{\pi_*}^2$ by the positive fixed masses and bounded targets. The first term of \eqref{eq:orthog} vanishes, and the second is $O(\epsilon^2)$ since $\int\phi_P F_{\pi_*}=1$. Any coupling must transfer at least $\epsilon$ off the diagonal, so $W_p^p\geq\epsilon d_{\min}^p$ with $d_{\min}>0$ the minimum separation. For any exponent $s<2p$ the ratio of the deficit to $W_p^s$ tends to zero. This proves Theorem~\ref{thm:stable}.

\section{Finite support, affine lines and the affine benchmark}
For $m\leq5$, projection of a prior carried by at most $m$ points omits at least $6-m$ members of $S$. If $l_1\leq\dots\leq l_6$ are the sorted lower mass endpoints of the root box, then $T\geq\sum_{j=1}^{6-m}l_j$. Specifically the three pair mass lower endpoints are $q_{10}-r_b$, $q_{20}-r_b$, $1-q_{10}-q_{20}-2r_b$, each divided by two and counted twice. Applying \eqref{eq:tv} gives Table~\ref{tab:cardinality}. No restriction is placed on locations or symmetry of the competing finite prior.

\subsection{New line-supported deficit}
Consider $\ell=\{x:n_0^\top x=h\}$, $\norm{n_0}=1$. For any prior $\nu$ carried by $\ell\cap K$, every coupling with $\pi_*$ gives
\begin{align*}
W_1(\nu,\pi_*)&\geq\int \dist(x,\ell)d\pi_*(x)\\
&=\sum_j \tfrac{q_j}{2}\left(|n_0^\top v_j-h|+|-n_0^\top v_j-h|\right)\\
&\geq f(n_0):=\sum_j q_j|n_0^\top v_j|.
\end{align*}
Parameterize $n_0$ by its angle. Between consecutive zeros of the summands, $f''=-f<0$, because the $v_j$ span the plane. It follows that the minimum is at an endpoint of one of these intervals, i.e. at a direction perpendicular to some $v_i$. Thus
\begin{equation}\label{eq:linesupport}
\min_{\norm{n_0}=1} f(n_0)=\min_i\sum_{j\ne i}q_j|\det(v_i,v_j)|.
\end{equation}
This formula is exact. Since $\norm{v'(t)}=2/(1+t^2)\leq2$, the root box gives $\norm{v_i-v_{i0}}\leq2r_b$. All these vectors are unit vectors, so $|\det(v_i,v_j)|\geq |\det(v_{i0},v_{j0})|-4r_b$. Using the mass lower endpoints, three exact rational direction bounds are computed by \texttt{audit.py}. Their minimum is greater than $0.12923$ (the exact certified bound is approximately $0.12923265467$). The rational product with $C_W$ in \eqref{eq:w1} exceeds $1.346\times10^{-13}$, proving \eqref{eq:line} uniformly, including for measures with infinitely many support points on a line.

For completeness, the minimax value of a compact nonempty subexperiment $A\subset K$ equals $\max_{\nu(A)=1} B(\nu)$. Indeed $B$ is weakly continuous on the probability measures on $A$: in the integral formula for the Bayes risk the bounded target and the compact-state Gaussian envelope allow dominated convergence. A maximizer $\eta$ exists by compactness. For $\eta_t=(1-t)\eta+t\delta_x$, $x\in A$, its Bayes estimators converge pointwise to $g_\eta$ and are bounded. The bounds
\[
(1-t)B(\eta)+tR(g_{\eta_t},x)\leq B(\eta_t)
\leq(1-t)B(\eta)+tR(g_\eta,x)
\]
show that $R(g_\eta,x)\leq B(\eta)$ at a maximizer (divide by $t>0$ and take the limit). This proves the equality via the saddle argument. Apply it with $A=K\cap\ell$; the exact rational lower bound in \eqref{eq:linesupport} gives the uniform strict deficit for the supremum of line-subexperiment risks. This establishes Corollary~\ref{cor:dimension}.

\subsection{Loss from restricting the observation to a linear scalar}
\begin{corollary}[Uniform linear compression loss]\label{cor:compression}
Under the same certified saddle, for every nonzero $a\in\R^2$ and every measurable $h:\R\to\R$,
\[
 \sup_{x\in K}R(h(a^\top z),x)-R_*\geq
 \frac{1}{320000\cdot120^2\cdot400^4\cdot24}>3.5\times10^{-22}.
\]
The bound is uniform in $a,h$; the infimum over them still has this positive gap. It applies also to a linear statistic of $Y$ because $P^{1/2}$ is invertible. It does not exclude general nonlinear scalar statistics.
\end{corollary}
\begin{proof}
Use $G=\sqrt2 g_*$ and its six-point posterior weights. With $a_i=x_{i1}+x_{i2}$, $\nabla G=\operatorname{Cov}_z(a_i,x_i)$. At $z_0=(0,0)$ and $z_1=(2,0)$, directed rational interval evaluation on the root box by \texttt{audit\_compression.py} certifies, for $u_i=\nabla G(z_i)$,
\[
 \det(u_0,u_1)>0.0188,\qquad \norm{u_0}<1.02,\quad \norm{u_1}<0.08.
\]
Each exponential is enclosed by its degree-64 Taylor sum and a geometric remainder at directed endpoints (or reciprocal for negative arguments). In an orthonormal basis containing any unit $w$, the determinant bound implies
$\max_i|w^\top u_i|>1/60$, since $|\det(u_0,u_1)|\leq(\norm{u_0}+\norm{u_1})\max_i|w^\top u_i|$.
The second directional derivatives of $G$ are third central posterior moments of $a_i$ and two directional state coordinates. Since $|a_i-G|\leq2\sqrt2<3$ and the variance of a unit directional state coordinate is at most one, Cauchy--Schwarz gives $\norm{\nabla^2G}_{\rm op}\leq3$. For $v=a/\norm a$, choose $w$ perpendicular to $v$ and a center $z_i$ as above. On the square $z_i+sv+tw$, $|s|,|t|\leq\rho=1/800$, the derivative in $t$ has fixed sign and magnitude greater than $1/120$, because $1/60-6\rho>1/120$.

Each Gaussian component of the score marginal under $\pi_*$ has density greater than $1/320000$ on this square: $\norm{P^{-1/2}z}\leq2+2\rho$, $\norm{P^{1/2}x_i}^2\leq1+19(3/10)^2<4$, so the exponent cost is less than $(4+2\rho)^2/2<9$. Use $2\pi\sqrt{20}<32$ and $e^9<10000$. For each fixed $s$, $h(a^\top z)$ is constant in $t$. Put $L=2\rho=1/400$. The uniform-interval variance identity gives, for $f(t)=G(z_i+sv+tw)$ and any constant $c$,
\[
 \int (f-c)^2\,dt\geq\frac1{2L}\int\!\!\int(f(t)-f(t'))^2\,dt\,dt'\geq\frac{L^3}{12\cdot120^2}.
\]
Integrate over $s$, divide by two to return to the unscaled posterior, and use the density bound. Posterior orthogonality under $\pi_*$ bounds the excess worst risk below by this integrated squared error. Infinite-risk decisions trivially obey the claim. This proves the stated uniform bound. It is conservative; no optimal constant or general impossibility of nonlinear scalar reduction is claimed.
\end{proof}

\subsection{Comparison with the best affine decision rule}
For an affine score estimator $a^\top z+h$, the minimax intercept is $h=0$ by symmetry. Its worst risk is then $a^\top Pa+\norm{Pa-b}^2$. Minimizing gives $a=(I+P)^{-1}b$ and risk $R_{\mathrm{aff}}=b^\top(I+P)^{-1}b=23/84$. Equation~\eqref{eq:value} certifies a relative reduction $1-R_*/R_{\mathrm{aff}}>0.118956$. This is relative to genuinely affine rules, not clipped affine rules. It is consistent with the general squared-loss bound $R_{\mathrm{aff}}\leq(5/4)R_*$ in \cite[Corollary 1]{donoho}. That work's hardest-line result for affine estimation does not assert equality for the unrestricted nonlinear risk. The line deficit gives an explicit distinction in this model, not a claim of priority for nonlinear improvements or a general impossibility theorem for dimension reduction.

\section{Reproduction and limitations}
The original fixed-integer numerical route and a second route based on directed binary interval arithmetic establish the required finite inequalities. The original archive \nolinkurl{GAUSS-01-G19-PRE.zip} and its nested proof records accompany the frozen verification package, accessible through the PAPER-PRE parent. Twelve original primary programs were rerun in the preceding replay stage. The subsequent independent primary stage regenerated the stationary root, Taylor jets, circle nodes, complete risk grid and mass Gram using a different numerical implementation; five output certificates matched on a second extraction. Both routes use the same analytic quadrature, derivative and interpolation estimates. Appendix~\ref{app:certificate} identifies the exact certificate interfaces and error budgets. No new primary integrations were run for the line and compression corollaries. The preceding line-corollary calculation was an exact-rational computation. For the compression corollary the frozen parent audit was replayed and the new compression gradients and loss bound were verified with directed rational arithmetic; no primary integration was rerun. The complete parent sources, proof notes and replay comparison records are retained in a separate verification archive. This TeX deposit does not include the executable code, and a public archive identifier has not yet been assigned. The finite bounds depend on those numerical and analytic certificates; they are not formal proof-assistant statements.

No general assertion about support count under parameter changes or universal optimality of the constants is made. The results are internal and have not undergone external peer review. Bibliographic comparisons are limited to the passages and records described in the literature note, and do not establish priority. The work was primarily generated with OpenAI ChatGPT and Python-based computational checks. The author reports having checked and understood part of the proof. No funding or competing interests are declared. No external peer review or proof-assistant formalization is claimed.

\appendix
\section{Certificate interfaces and analytic allowances}\label{app:certificate}
This appendix describes the inputs, mathematical error budget and checkable interface for the finite part of the proof. The detailed source proof notes (G12, G14, G15, G17--G19), the independent primary-kernel proof supplement and exact certificate JSON files are retained in the separate verification archive. In particular the source notes contain the full derivative and interpolation calculations that are summarized here. The original route uses directed fixed-point intervals with denominator $10^{45}$, nonnegative Taylor expansion of the exponential after range reduction, repeated squaring and reciprocal. The second route uses outward-rounded binary intervals with at least 64 significand bits and rational serialization of scalar endpoints; it is conditional on correctly rounded basic operations and adjacent-representable rounding on the tested platform.

\subsection{Gaussian quadrature budget}
For a scalar analytic integrand including its Gaussian density, the sequential one-coordinate trapezoidal contour argument bounds the infinite-grid error by $2M/(e^{2\pi a/h}-1)$ for strip half-width $a$, spacing $h$ and per-boundary $L^1$ bound $M$. This is obtained by contour shifting the nonzero Fourier modes of Poisson summation, then summing a geometric series. Apply it successively in the two axes; a bound on the other coordinate's grid sum is required, not only its continuous integral. A finite Gaussian normalization with error at most $d_0<1$ increases a numerator error $e$ to at most $(e+I d_0)/(1-d_0)$ when the absolute continuous integral is at most $I$.

For the stationary gradient and Hessian, on single-axis shifts of widths $(1,3)$ the phase of each positive likelihood term is at most one in absolute value. Thus $\Re D\geq\frac12\sum_i|f_i|$, $|G|\leq3$, $|a_i-G|<5$. With $K_z=|\Re z_1|+2|\Re z_2|+24$ and $J_z=4|\Re z_1|+2|\Re z_2|+120$, the first and second derivative likelihood factors are bounded by $K_z,J_z$. Product differentiation in \eqref{eq:grad}--\eqref{eq:hess} gives Gaussian-mixture envelopes $50(z_1^2+z_2^2+27)$ and $4000(z_1^2+z_2^2+1000)$ in the real coordinates, respectively. The tilted Gaussian means have magnitudes at most $(1,6)$ and the strip modulus factor is less than two. Bounding discrete moments by integrals over centered mesh cells gives $M=10^5,2\times10^7$ and $I=5000,5\times10^6$ for gradient and Hessian. The omitted tails are bounded by $10^{-21}$; the base normalization error is bounded by
\[
d_0=8/(10^{20}-1)+8/(10^{30}-1)+10^{-26}.
\]
The two trapezoidal denominators exceed $10^{20}-1$ and $10^{30}-1$ by the steps and strip widths. These rational budgets give the per-entry allowances in Section~\ref{sec:root}.

For the risk and local derivative grid, the steps are $(1/5,1/2)$ with the same strip widths. The supplied complex-state Gaussian envelopes give $M=8000$, $I=300$, discarded integral at most $10^{-15}$ and $d_0=8/(10^{13}-1)+8/(10^{15}-1)+10^{-19}$. The denominators exceed $10^{13}-1$ and $10^{15}-1$, yielding allowance $2\times10^{-9}$. This budget applies to both the Taylor coefficients and circle nodes, using coefficient extraction by the Cauchy integral on the parameter circle and direct Gaussian domination. The square risk grid uses the same allowance with shifted Gaussian normalization. The source bounds are analytic; matching outputs alone would not justify them.

\subsection{Local and global interpolation}
At a unit representative $v$, expand $x(u)=v\cos(u/4)+v_\perp\sin(u/4)$. The loss polynomial is $(G-x_1(u)-x_2(u))^2/2$. Multiply its series by the relative density series $e^{k(u)-k(0)}$ with $k(u)=z^\top x(u)-x(u)^\top P x(u)/2$. The radial derivative polynomial is the loss times $(z^\top x-x^\top Px)$ minus $(G-x_1-x_2)(x_1+x_2)$. The exponential coefficients satisfy $e_0=1$, $n e_n=\sum_{j=1}^n j k_j e_{n-j}$. Integrating with the Gaussian weight at the representative gives the Taylor coefficients. On $|u|\leq1$, Cauchy bounds for the integrated risk and radial derivative are $10$ and $280$. For a local angular radius $d_j$, write $u_0=4d_j$ and denote the risk and radial derivative coefficient intervals by $C_n,E_n$. The exact root gives $C_1=0$. With $|I|_{\max}=\max(|\inf I|,|\sup I|)$, the lower bounds evaluated by the code are
\begin{align*}
a_j&=-16\left(\sup C_2+\sum_{n=3}^{8}|C_n|_{\max}u_0^{n-2}+10\frac{u_0^7}{1-u_0}\right),\\
b_j&=\inf E_0-\sum_{n=1}^{4}|E_n|_{\max}u_0^n-280\frac{u_0^5}{1-u_0}-\frac{200}{5000}.
\end{align*}
The numerical checks give $a_j>3/100000$ and $b_j>1/40$. Here the radial extension uses a second radial derivative bound of $200$.

For circle interpolation in $t$, the analytic disk of radius $1/10$ about any real band point maps to an angular displacement of modulus less than $1/4$. Hence the seventh derivative divided by $7!$ is bounded by $10\times10^7$ for risk and $280\times10^7$ for radial derivative. The interpolation product and Bernstein coefficient enclosure certify the $600$ intervals. The inward band extension uses the separate bound $1573/50$ for the second radial derivative. For the global square grid, the third partial derivative bounds $(33,124,460,1685)$ for $(111,112,122,222)$ control the Hessian finite-difference and triangular interpolation errors. Lower integer posterior moment approximations are quantized with $V_Q=2\times10^8$, and lower one-axis normalized weights with $W_Q=10^{10}$. The respective maximum posterior errors in units are $8,17$, and maximum row deficits $38,68$. Two product/floor steps lose less than $2/V_Q$; the resulting first and second moment errors are at most
\begin{align*}
e_1&=(8+2)/V_Q+2(38+68)/W_Q,\\
e_2&=(17+2)/V_Q+3(38+68)/W_Q.
\end{align*}
The node risk error is $(e_2+4e_1)/2+2\times10^{-9}=1039/5000000000$. The product sum is bounded by $3V_QW_Q<2^{63}$. Disk-aware affine triangle maxima use the intercept plus an outward bound for the Euclidean gradient norm. The source interpolation lemma uses the lower Hessian, matching triangle covariance signs and the third-partial bounds, followed by exact integer ceilings. All $12,792$ boundary triangles are included. This and the band coverage establish the uniform comparison \eqref{eq:grid}; the continuous bounds, not the number of samples, are essential.

\subsection{Reproduction map}
From the separately retained AUTHOR-PRE verification archive, extract the frozen PAPER-PRE source ZIP in \texttt{sources/}, then its nested INDEPENDENT-PRE source ZIP. Follow the latter README to run \texttt{independent.py}, \texttt{local\_gram.py}, \texttt{disk.py} and \texttt{final\_audit.py} in order. The first integrates the root and circle nodes; the second certifies the jets, continuous intervals and Gram; the third generates the full grid; the fourth checks rational consequences. The exact outputs are archived alongside the programs. For the affine-line result, \texttt{python audit.py} in the extracted PAPER-PRE parent checks the parent chain and rederives the rational determinant and mass bounds without floating-point calculations. The generated certificate includes the exact lower bound in \eqref{eq:linesupport}. In the retained AUTHOR-PRE verification package, \texttt{python audit\_compression.py} replays that audit and generates the rational gradient and compression certificate for Corollary~\ref{cor:compression}. The mathematical proof of the line result is independent of a grid of possible line directions.

\end{document}